\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=27mm]{geometry}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Exact rank 31 for three elliptic curves over Q, conditional on recent announcements},pdfauthor={Jannik Wappler}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\id}[1]{\href{https://elliptic-rank.icarm.cloud/curve/#1}{\##1}}
\newtheorem{theorem}{Theorem}
\begin{document}
\begin{center}
{\LARGE\bfseries Exact rank 31 for three elliptic curves over $\Q$,\\[4pt]
conditional on recent announcements\par}
\medskip
{\large Jannik Wappler\par}
\medskip
\begin{minipage}{0.94\linewidth}
\small\itshape
AI disclosure. OpenAI Codex assisted substantially with the research and prepared this note and its verification
code under the author's direction. Separate AI agents checked the calculations
and arguments. The note has not been reviewed by a human expert.
\end{minipage}
\end{center}
\begin{abstract}
Assuming the weak Birch--Swinnerton-Dyer and elliptic Riemann
hypothesis statements announced by OpenAI in December 2026, we verify
that ICARM \id{8383}, \id{3900} and the Alp\"oge--Howell curve
$E'_{31}$ (\id{302}) each have Mordell--Weil rank exactly 31 over $\Q$.
Two computations enclose the Gram determinants of the supplied points
away from zero and give explicit-formula bounds below $31.983$, $31.989$
and $32.999$, respectively. For the third curve the root number is essential
to this deduction. We supply rational test functions and block data for
checking the sums.
\end{abstract}

\section{Statement and context}
Write $N$ for the conductor of $E/\Q$ and use the normalization
\[
 \Lambda(E,s)=\left(\frac{\sqrt N}{2\pi}\right)^s\Gamma(s)L(E,s),
 \qquad \Lambda(E,s)=w_E\Lambda(E,2-s).
\]
We use two statements from the 19 December 2026 preprints \cite{O}.
Sutherland reports independent computational checks of Lean exports for
both statements \cite{S}, including a separate extraction of the elliptic
Riemann hypothesis. Our computations are outside that formalization.
\begin{theorem}\label{main}
Assume for each of the three curves the following two announcements of OpenAI.
\begin{itemize}
\setlength{\itemsep}{0pt}
\item[(W)] $\rk E(\Q)=\ord_{s=1}L(E,s)$ \emph{(weak BSD)}.
\item[(H)] Every zero of $\Lambda(E,s)$ has real part $1$ \emph{(elliptic RH)}.
\end{itemize}
Then the elliptic curves \id{8383}, \id{3900} and \id{302} in the
ICARM catalogue \cite{I} have $\rk E(\Q)=31$.
\end{theorem}
\begin{proof}
Section~\ref{points} gives 31 independent points in each case.
By (W) the central order is at least 31. Under (H), the upper bounds in
Table~\ref{bounds} force the first two orders below 32 and the third below 33.
For \id{302} the sign is $-1$, so the Taylor expansion of $\Lambda(E,1+s)$
is odd. Its order cannot be 32. The completing factors are regular and
nonzero at 1. Applying (W) gives the assertion.
\end{proof}
\newpage
Dujella's record history \cite{D} lists 31 as a lower-bound milestone
without a separate exact-rank-31 entry. This chronology is selective.
In fact, Jain's \emph{rankbound} 3.2 index \cite{J} already gives sharp
bounds for all three curves under the extended Riemann hypothesis (ERH)
for Dedekind zeta functions. The Alp\"oge--Howell entry \id{302}
also records an earlier BSD and GRH determination. We make no priority claim.

Jain obtained exact rank 32 under Dedekind ERH for all nine curves of rank
at least 32 known on 8 December 2026. Dujella discusses the subsequent
status in light of ERH announcements, including those by Alp\"oge and
a collaborator and by OpenAI. He also points out the analytic route for
the Elkies--Klagsbrun--Li curve via the December announcements and
Hackfort's bound \cite{H}. Our separate computation for \id{8329}
reproduces Jain's rank-32 result under (W) and (H).
The argument here uses neither Dedekind ERH nor the leading-coefficient
part of BSD.

\section{Certified independence and local data}\label{points}
For each curve the ancillary file \texttt{curves.json} gives the five
integers $[a_1,a_2,a_3,a_4,a_6]$ of the minimal equation
\[
 y^2+a_1xy+a_3y=x^3+a_2x^2+a_4x+a_6,
\]
the conductor, bad primes and 31 pairs of rational coordinates. We
substituted the points exactly. For $x(P)=A/B$ in lowest terms let
$H_x(P)=\max(|A|,|B|)$ and put
\[
 h(P)=\lim_{n\to\infty}4^{-n}\log H_x(2^nP),\qquad
 G_{ij}=\tfrac12\big(h(P_i+P_j)-h(P_i)-h(P_j)\big),
\]
with $h(O)=0$. This convention is twice the canonical height defined
with a factor $1/2$. The determinant here is the regulator on the given
points. We make no saturation assertion.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Curve & $\log N$ (approx.) & $w_E$ & Common outer enclosure for $\det G$\\
\midrule
\id{8383} &303.393&$-1$&$[9.05568,9.05570]\cdot10^{35}$\\
\id{3900} &325.255&$-1$&$[7.53,7.67]\cdot10^{36}$\\
\id{302}  &375.222&$-1$&$[5.52036,5.52038]\cdot10^{39}$\\
\bottomrule
\end{tabular}
\end{center}
Both computations gave overlapping positive intervals. The pairing is
positive semidefinite with torsion kernel, so these points are independent.

\paragraph{Height error.}
Let $F,G_0$ be the homogeneous quartics giving duplication on the
$x$-line, $R\ne0$ their integral resultant, and $M$ the largest absolute
coefficient. The adjugate of their Sylvester matrix expresses each of
$RX^7,RZ^7$ as a combination of $F,G_0$ with integral cubic multipliers
of coefficient size at most $7!M^7$. At a primitive pair the common
factor divides $R$. On the real unit sup sphere the output sup norm lies
between $|R|/(8!M^7)$ and $5M$.
Consequently one may bound the absolute one-step logarithmic
height error by $C=\log(8!M^7)$ even after removing the common factor.
Telescoping gives the error $C/(3\cdot4^k)$ after $k$ doublings.
\newpage
One implementation changed to a short model, used an unfactored
modulus $|R|^k$ for the common factors, and computed sums of points at
$k=26$ with 640-bit balls. Dividing by a common factor costs at most
one power of $|R|$ of precision. The change of $x$ alters logarithmic
height by a bounded amount and leaves its limit unchanged. The other
implementation used the original equation, differences of points and
separate prime-adic losses, with $k=48$, 512-bit balls and the looser
constant $C+\log|R|$. Their respective per-height tails were below
$1.7\cdot10^{-13}$ and $1.3\cdot10^{-26}$ on the three curves.
Both determinants were computed by interval arithmetic.

\paragraph{Local checks.}
We verified primality and exhausted the discriminant by division.
We checked the conductor exponents and signs using local reduction
formulas \cite{R} and independently with PARI/GP. For \id{302} the
conductor exponents are one except at 5, where the exponent is two
and the sign is $-1$. There are ten negative finite signs in total.
Including the real place gives $w_E=-1$.

\section{The explicit formula}\label{explicit}
We follow Bober \cite{B} and use optimized windows as in Hackfort
\cite{H}. Fix $T=\log X$. Let $f$ be even, supported on $[-1/2,1/2]$
and of integral one. Write
\[
 H(u)=\int_{\mathbb R} f(t)f(t+u)\,dt,\qquad
 W(y)=\left|\int_{\mathbb R}f(t)e^{iTyt}\,dt\right|^2.
\]
Under (H) write the zeros as $1+i\gamma$, counted with multiplicity.
Since $W(0)=1$ and $W(\gamma)\ge0$, the analytic rank is at most
$S=\sum_\gamma W(\gamma)$. In the above normalization the explicit
formula reads
\begin{align*}
 S=\frac{2}{T}\bigg[&
 H(0)\Big(\tfrac12\log N-\log(2\pi)-\gamma_{\rm E}\Big)
 +\int_0^\infty\frac{H(0)-H(x/T)}{e^x-1}\,dx\\
 &-\sum_{p^k<X}\frac{\log p}{p^k}\,A_{p,k}\,H(k\log p/T)\bigg].
\end{align*}
Here $\gamma_{\rm E}$ is Euler's constant. At a good prime,
$A_{p,k}$ is the $k$th power sum of the roots of $z^2-a_pz+p$,
where $a_p=p+1-\#E(\mathbb F_p)$. At bad primes $A_{p,k}=a_p^k$
with $a_p=1,-1,0$ for split multiplicative, nonsplit multiplicative
and additive reduction, respectively. The boundary weight $H(1)$ is zero.

\paragraph{Window parameters.}
We used $f(t)=\sum_{j=0}^8 c_j(2t)^{2j}$ on the support. The sum is
a quadratic form in $c$ with constraint $\sum c_j/(2j+1)=1$.
We solved the constrained system, rounded the nonconstant coefficients
in ordinary powers of $t$ to multiples of $10^{-12}$, and restored
the integral exactly by adjusting the constant. The field \texttt{h}
in each record gives the final coefficients of $1,t,\ldots,t^{16}$
as integer numerator-denominator pairs. Only the resulting rational
test is used in the verification.
\newpage
\begin{table}[t]
\centering
\caption{Upper endpoints rounded upwards. The column $f=1$ uses the
same support and prime cutoff.}\label{bounds}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Curve & $X$ & Primes & $f=1$ & Optimized $S$\\
\midrule
\id{8383}&50\,000\,000&3\,001\,134&32.812&31.982662\\
\id{3900}&250\,000\,000&13\,679\,318&32.680&31.988059\\
\id{302}&7\,400\,000\,000&341\,426\,904&33.427&32.998027\\
\bottomrule
\end{tabular}
\end{table}
\paragraph{Numerical certification.}
For $H(u)=\sum_{j=0}^{33}H_j u^j$ on $[0,1]$, expansion of
$(e^x-1)^{-1}$ and integration on either side of $T$ give the
archimedean integral as
\[
 \sum_{j=1}^{33}\frac{j!}{T^j}
 \left(\frac{H^{(j)}(1)}{j!}\operatorname{Li}_{j+1}(1/X)
       -H_j\zeta(j+1)\right).
\]
The term of order zero at the endpoint cancels by $H(1)=0$.
One evaluation used PARI traces and 192-bit Arb sums of
$a_p(\log p)^{j+1}/p$, $0\le j\le33$, combined at 288 bits.
The other used \textsc{smalljac} \cite{K}, independent bad-place
calculations and 320-bit Arb arithmetic. We compared the entire
trace sequences. In particular at the bad prime 7547 for \id{302}
we used the split-node trace $+1$ after correcting a discrepancy
in the initial treatment of bad primes.

For the second sum group primes as $p=P(1+x)$, $0\le x\le1/256$.
Expand $\log(P(1+x))H(\log(P(1+x))/T)/(1+x)$ using the polynomial
extension of $H$. On $|x|=1/2$ its modulus is at most
$B=2(T+1)\sum_j|H_j|(1+1/T)^j$. Cauchy's estimate bounds the
tail after $J$ terms by $2B/128^J$. Since
$\sum_{p<X}|a_p|/P\le8\sqrt X$, the total error before scaling
is at most $16B\sqrt X/128^J$. We used $J=24$ and exact integer
moments in each bin. Both methods included all higher prime powers
separately. Their intervals overlap with radii below $10^{-14}$.

\paragraph{Reproduction.}
With Python and \texttt{python-flint} 0.9.0, run
\texttt{python -B verify.py --quick} beside the data. This checks
the equations and local data and recomputes Table~\ref{bounds}'s
optimized bounds from stored prime moments. It trusts those moments.
Use \texttt{--heights} for both regulator computations. With PARI/GP
on the search path, \texttt{--id 302 --blocks 0 1} regenerates the first
block, including the trace digest. The complete half-open block ranges
start at 0 and end at 5, 25 and 740 respectively in table order.

\paragraph{Acknowledgements.}
I thank ICARM (NSF grant DMS 2425401) and the curve contributors.
AI assistance included code, exposition and independent checks of
the bounds. I take responsibility for this note.


\newpage
\begin{thebibliography}{10}
\setlength{\itemsep}{7pt}
\bibitem{B} J.~W. Bober,
\href{https://arxiv.org/abs/1112.1503}{Conditionally bounding analytic ranks of elliptic curves},
ANTS X, Open Book Series \textbf{1} (2013), 135--144.
\bibitem{D} A. Dujella,
\href{https://web.math.pmf.unizg.hr/~duje/tors/rankhist.html}{History of elliptic curves rank records},
University of Zagreb, online table and commentary.
\bibitem{H} S. Hackfort,
\href{https://hexagonmath.org/2610.00346v1}{Optimal windowed test functions for bounding analytic ranks of elliptic curves},
Hexagon 2610.00346v1 (2026).
\bibitem{I} ICARM,
\href{https://elliptic-rank.icarm.cloud/}{Elliptic Curve Rank Leaderboard},
entries \id{8383}, \id{3900}, \id{302} and \id{8329}.
\bibitem{J} R. Jain, \href{https://zenodo.org/records/24984593}{Rankbound, version 3.2},
Zenodo, 8 December 2026. See the ICARM index by curve number.
\bibitem{K} K.~S. Kedlaya and A.~V. Sutherland,
\href{https://arxiv.org/abs/0801.2778}{Computing $L$-series of hyperelliptic curves},
ANTS VIII, LNCS \textbf{5011} (2008), 312--326.
See also \href{https://math.mit.edu/~drew/smalljac.html}{\textsc{smalljac}}.
\bibitem{O} OpenAI,
\href{https://github.com/openai/math/tree/main/preprints/On-the-Birch-and-Swinnerton-Dyer-Conjecture-for-elliptic-curves-over-Q-December-19-2026}{On the Birch and Swinnerton-Dyer conjecture for elliptic curves over $\Q$}
and
\href{https://github.com/openai/math/tree/main/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026}{The Riemann hypothesis for elliptic curves over $\Q$ and their symmetric powers},
preprints, 19 December 2026.
\bibitem{R} O. Rizzo,
\href{https://doi.org/10.1023/A:1022669121502}{Average root numbers for a nonconstant family of elliptic curves},
Compositio Math. \textbf{136} (2003), Tables I--III.
\bibitem{S} A.~V. Sutherland,
\href{https://math.mit.edu/~drew/openai-bsd/}{Verification files for Lean proofs of the weak Birch and Swinnerton-Dyer conjecture and related results},
MIT, December 2026.
\end{thebibliography}
\end{document}